\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Authenticated Byzantine Agreement with predictions needs no resilience gap: O(min\{f{,} B/n\}+1) rounds at t = \ensuremath{\lfloor}(n\ensuremath{-}1)/2\ensuremath{\rfloor}},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Authenticated Byzantine Agreement with predictions needs no resilience gap: O(min\{f, B/n\}+1) rounds at t = \ensuremath{\lfloor}(n\ensuremath{-}1)/2\ensuremath{\rfloor}}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-17 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/authenticated-ba-predictions-optimal-resilience}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/authenticated-ba-predictions-optimal-resilience/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/authenticated-ba-predictions-optimal-resilience/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

We give a deterministic authenticated synchronous Byzantine Agreement protocol \ensuremath{\Pi}\_n with classification predictions that tolerates the optimal number t = \ensuremath{\lfloor}(n\ensuremath{-}1)/2\ensuremath{\rfloor} of Byzantine processes, with no \ensuremath{\varepsilon} slack. For every n \ensuremath{\ge} 3, every f \ensuremath{\le} t, every
B \ensuremath{\le} n\ensuremath{^{2}} and every binary input assignment, \ensuremath{\Pi}\_n satisfies Agreement, Strong Unanimity and Termination. Every honest process decides within 10752\ensuremath{\cdot}(min\{f, B/n\}+1) rounds, halts at most 7 rounds later, and honest processes send O(n\ensuremath{^{5}}\ensuremath{\kappa}) bits in
total. Here B is the number of wrong prediction bits held by honest processes and \ensuremath{\kappa} is the signature length. The protocol has three parts: a prediction-independent safety shell (phase king over a three-grade authenticated graded consensus,
in which every process may use a different king in each phase), a round-robin king sequence that gives the O(f) bound, and a prediction-driven king selection that gives the O(B/n) bound. The selection uses id-windows with evenly spaced
starts and a support-filtered candidate set of at most two elements, tried in both id orders. The proof is written by hand and is not machine-checked. An exact finite census (26,999,098 cases) checks the finite and arithmetic lemmas on
bounded domains and runs 48 proposal-layer sanity simulations; it does not prove the theorem. The adversary is static and inputs are binary. The O(n\ensuremath{^{5}}\ensuremath{\kappa}) bit complexity is far from the O(n\ensuremath{^{2}}\ensuremath{\kappa}) known at fixed slack, so communication efficiency
at optimal resilience is open.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

\subsection{1.1 Problem statement}\label{problem-statement}

In Byzantine Agreement with predictions, every process p holds a prediction a\_p \ensuremath{\in} \{0,1\}\ensuremath{^{n}} of which processes are honest. The predictions may be wrong, and the protocol does not know how wrong. With B the total number of wrong prediction
bits held by honest processes, the goal is round complexity O(min\{B/n, f\}+1), which is constant for good predictions and never worse than the classical O(f+1) when predictions are useless. In the authenticated (PKI) synchronous setting
the classical resilience limit is t \textless{} n/2. The question is whether the optimal t = \ensuremath{\lfloor}(n\ensuremath{-}1)/2\ensuremath{\rfloor} can be reached, or whether a gap t \textless{} (1/2 \ensuremath{-} \ensuremath{\varepsilon})n is necessary.

\subsection{1.2 Closest prior work}\label{closest-prior-work}

\begin{itemize}
\tightlist
\item
  \textbf{Byzantine Agreement with Predictions} (arXiv:2505.01793, Ben-David et al., PODC 2025) introduced the model with classification predictions and the cost measure B.
\item
  \textbf{Predictions Can Only Help! Communication Efficient Byzantine Agreement with Predictions} (arXiv:2605.12935, Dufay, Dzulfikar, Gilbert) gives communication-efficient authenticated protocols, with O(n\ensuremath{^{2}}\ensuremath{\kappa}) bits at t \textless{} (1/2 \ensuremath{-}
  \ensuremath{\varepsilon})n.~Its \S{}8 asks whether the \ensuremath{\varepsilon} gap in the authenticated setting is needed.
\item
  \textbf{Resilient Byzantine Agreement with Predictions} (arXiv:2605.19452) studies the trade-off between resilience and prediction accuracy.
\item
  \textbf{Decoupling Faults from Uncertainty: Message-Efficient Byzantine Agreement with Local Predictions} (arXiv:2611.31202) studies a local-error promise model.
\item
  arXiv:2611.11370 is prior work in the unauthenticated t \textless{} n/3 setting.
\item
  \textbf{What is new.} The shell components (signed graded consensus, phase king) are classical. The new content is the prediction-driven king selection that never relies on a prediction-dependent quorum: evenly spaced id-windows (Lemmas 6
  and 7) and a support-filtered candidate set of size at most two whose two id orders are both tried (Lemma 8). Together with the shell they show that the \ensuremath{\varepsilon} gap is not needed for the round bound. The author did no literature search, and the
  screen of later citing work was partial, so novelty is not verified.
\end{itemize}

\subsection{1.3 Summary of contributions}\label{summary-of-contributions}

\begin{itemize}
\tightlist
\item
  \texttt{T1}: the theorem of \S{}3, the protocol \ensuremath{\Pi}\_n at optimal resilience (hand proof, \S{}4).
\item
  \texttt{C1}: an exact finite census of the finite and arithmetic lemmas on bounded domains, with 48 proposal-layer sanity simulations. It is sanity evidence only (\S{}4.8).
\end{itemize}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

\begin{itemize}
\tightlist
\item
  Processes are 0, \ldots, n\ensuremath{-}1 with n \ensuremath{\ge} 3, and t = \ensuremath{\lfloor}(n\ensuremath{-}1)/2\ensuremath{\rfloor} is known. Rounds are synchronous and lock-step, all processes start in round 1, and channels are reliable and point-to-point.
\item
  A PKI provides unforgeable signatures of \ensuremath{\kappa} bits, \ensuremath{\kappa} \ensuremath{\ge} log n.~Every signed statement carries a tag naming its protocol instance, phase and kind, so signatures cannot be replayed elsewhere. The phase index never exceeds n+2 and window
  indices are below n, so tags have O(log n) bits.
\item
  A \textbf{static} adversary corrupts a set F of f \ensuremath{\le} t processes. f is unknown to the protocol. Corrupted processes behave arbitrarily but cannot forge signatures of processes outside F. H = {[}n{]} ~F is the set of honest processes,
  \textbar H\textbar{} = n \ensuremath{-} f \ensuremath{\ge} (n+1)/2.
\item
  Each process p receives a prediction a\_p \ensuremath{\in} \{0,1\}\ensuremath{^{n}}, where a\_p{[}x{]} = 1 means ``x is predicted honest''. Let truth(x) = 1 iff x \ensuremath{\in} H. For p \ensuremath{\in} H, let e\_p = \#\{x : a\_p{[}x{]} \ensuremath{\ne} truth(x)\} (this includes p's bit about itself), and for
  any x let m\_x = \#\{p \ensuremath{\in} H : a\_p{[}x{]} \ensuremath{\ne} truth(x)\}. Then \textbf{B = \ensuremath{\Sigma}\_\{p\ensuremath{\in}H\} e\_p = \ensuremath{\Sigma}\_x m\_x \ensuremath{\le} \textbar H\textbar\ensuremath{\cdot}n \ensuremath{\le} n\ensuremath{^{2}}}. Bits held by Byzantine processes are not counted.
\item
  Inputs are v\_p \ensuremath{\in} \{0,1\}. \textbf{Agreement:} no two honest processes decide differently. \textbf{Strong Unanimity:} if every honest process has input v, every honest process that decides, decides v. \textbf{Termination:} every honest
  process decides.
\item
  Round complexity is the round in which the last honest process decides. Bit complexity counts bits sent by honest processes.
\item
  Notation: \ensuremath{\tau} := n \ensuremath{-} t. Then \ensuremath{\tau} \textgreater{} n/2, \ensuremath{\tau} \ensuremath{\ge} t+1 \textgreater{} f, and n \ensuremath{-} f \ensuremath{\ge} \ensuremath{\tau}. Let \ensuremath{\mu} := min\{f, B/n\}.
\end{itemize}

\section{3. Main Results}\label{main-results}

\subsection{\texorpdfstring{Theorem 1 (\texttt{T1}): optimal-resilience authenticated Byzantine Agreement with
predictions}{Theorem 1 (T1): optimal-resilience authenticated Byzantine Agreement with predictions}}\label{theorem-1-t1-optimal-resilience-authenticated-byzantine-agreement-with-predictions}

For every n \ensuremath{\ge} 3 let t = \ensuremath{\lfloor}(n\ensuremath{-}1)/2\ensuremath{\rfloor}. The protocol \ensuremath{\Pi}\_n of \S{}4.1 has the following properties for every f with 0 \ensuremath{\le} f \ensuremath{\le} t, every set F of f Byzantine processes, every Byzantine strategy, every prediction assignment (a\_p)\_\{p\ensuremath{\in}{[}n{]}\} (hence
every 0 \ensuremath{\le} B \ensuremath{\le} n\ensuremath{^{2}}) and every binary input assignment.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Agreement and Strong Unanimity hold.
\item
  Every honest process decides by round 10752\ensuremath{\cdot}(min\{f, B/n\}+1) and halts at most 7 rounds later.
\item
  Honest processes send O(n\ensuremath{^{5}}\ensuremath{\kappa}) bits in total.
\end{enumerate}

The constant 10752 is universal; it does not depend on n, f or B. The constant and the bit bound are not optimized.

\subsection{\texorpdfstring{Finite census (\texttt{C1}): the finite and arithmetic lemmas pass exact bounded-domain
checks}{Finite census (C1): the finite and arithmetic lemmas pass exact bounded-domain checks}}\label{finite-census-c1-the-finite-and-arithmetic-lemmas-pass-exact-bounded-domain-checks}

An exact-integer stdlib-only script (\texttt{verification/census.py}) checks, over the domains of \S{}4.8, Lemma 2 (exhaustive abstract adversary enumeration, n \ensuremath{\in} \{3, 4\}), Lemma 3, Lemma 6 (all labelings, n \ensuremath{\le} 9), the inequalities used in
Lemmas 7 and 9, the explicit round bound of Theorem 1, and 48 proposal-layer sanity simulations. 26,999,098 cases are checked and all pass. This is sanity evidence on bounded domains. It does not prove Theorem 1.

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{4.1 The protocol \ensuremath{\Pi}\_n}\label{the-protocol-ux3c0_n}

\ensuremath{\Pi}\_n has three parts: (a) a prediction-independent safety shell (phase king over a three-grade graded consensus, where each process may use a different king in each phase), (b) a round-robin king sequence, which gives the O(f) bound, and
(c) a prediction-driven king selection, which gives the O(B/n) bound. Only (c) reads the predictions, and safety never depends on (c). The protocol never uses f, B, H, G or Q*; those appear only in the analysis.

\textbf{Graded consensus GC (3 rounds, t \textless{} n/2).} Instance I, input w\_p.

\begin{itemize}
\tightlist
\item
  \textbf{R1.} p sends the signed message \ensuremath{\langle}I,1,w\_p\ensuremath{\rangle}\_p to all.
\item
  \textbf{R2.} For every value w for which p received valid R1 signatures on \ensuremath{\langle}I,1,w\ensuremath{\rangle} from at least \ensuremath{\tau} distinct processes, p sends the \emph{echo message} \ensuremath{\langle}I,2,w\ensuremath{\rangle}\_p to all, attached to \ensuremath{\tau} of those signatures (its \emph{justification}). An
  echo message for w is \textbf{valid} if it carries its signer's signature and \ensuremath{\tau} valid signatures from distinct processes on \ensuremath{\langle}I,1,w\ensuremath{\rangle}.
\item
  \textbf{R3.} For every signer y and value w, p forwards to all at most one valid echo message signed by y for w: the first one received in R2, with ties broken in a fixed deterministic order. \emph{(Relay cap: a Byzantine y can make many
  distinct valid echo messages for the same w by attaching different justifications. The cap bounds honest forwarding at 2n messages per process; Lemma 2 needs only one forwarded witness per value.)}
\end{itemize}

\emph{Output.} Let D\_p be the set of valid echo messages p received in R2, W\_D(p) the set of their values, and W\_E(p) the set of values of all valid echo messages p has received by the end of R3. The \emph{value} is u if W\_D(p) = \{u\},
and otherwise p's input w\_p.~The \emph{grade} is 1 iff some u satisfies (i) D\_p contains echo messages for u from at least \ensuremath{\tau} distinct signers and (ii) W\_E(p) = \{u\}; the value is then u. Otherwise the grade is 0.

\textbf{Three-grade GC3 (6 rounds).} Run GC on input v to get (v\_a, g\_a), then run GC on v\_a to get (v\_b, g\_b). The output value is v\_b. The grade is 2 if g\_a = g\_b = 1, 1 if g\_b = 1 and g\_a = 0, and 0 if g\_b = 0.

\textbf{Setup rounds 1--3 (these use predictions).}

\begin{itemize}
\tightlist
\item
  \emph{Round 1 (reports).} p sends a\_p to all. Let r\_\{y\ensuremath{\to}p\} be the vector p received from y, treated as all-zero if missing or malformed. Let T\_p := \{y : a\_p{[}y{]} = 1\}. The \emph{local classification} is c\_p(x) = 1 iff \#\{y \ensuremath{\in}
  T\_p : r\_\{y\ensuremath{\to}p\}{[}x{]} = 1\} \textgreater{} \#\{y \ensuremath{\in} T\_p : r\_\{y\ensuremath{\to}p\}{[}x{]} \ensuremath{\ne} 1\}.
\item
  \emph{Guesses and windows} (computed from n alone). The guesses are the powers of two k with 32(k+1) \ensuremath{\le} n, in increasing order, and k\_max(n) is the largest one (k\_max := 0 if n \textless{} 64). For guess k let m\_k := 8(k+1) and \ensuremath{\sigma}\_k :=
  n \ensuremath{-} t \ensuremath{-} k. Window (k, j), j = 0, \ldots, m\_k \ensuremath{-} 1, has start s\_\{k,j\} := \ensuremath{\lfloor}j\ensuremath{\cdot}n/m\_k\ensuremath{\rfloor}. The \emph{proposal} \ensuremath{\pi}\_p(k,j) is the first id x in the cyclic order s\_\{k,j\}, s\_\{k,j\}+1, \ldots{} (mod n) with c\_p(x) = 1, or \ensuremath{\perp} if there is none.
\item
  \emph{Round 2 (proposals).} For every window w with \ensuremath{\pi}\_p(w) \ensuremath{\ne} \ensuremath{\perp}, p sends the signed message \ensuremath{\langle}prop, w, \ensuremath{\pi}\_p(w)\ensuremath{\rangle}\_p to all.
\item
  \emph{Round 3 (relay).} For every window w and signer y, p forwards to all the valid signatures of y on \ensuremath{\langle}prop, w, \ensuremath{\cdot}\ensuremath{\rangle} received in round 2, at most two with distinct proposed ids (the first two in a fixed order). \emph{(Relay cap: two
  conflicting signatures already prove equivocation, so a Byzantine signer cannot inflate honest traffic. Lemma 8 needs only the single signature a counting process received.)}
\item
  \emph{Candidate sets.} For a window w and process x, y is \emph{counted for x at p} if (1) p received in round 2 a valid signature of y on \ensuremath{\langle}prop, w, x\ensuremath{\rangle} (any process may have carried it), and (2) by the end of round 3 p has received no
  valid signature of y on \ensuremath{\langle}prop, w, x'\ensuremath{\rangle} with x' \ensuremath{\ne} x. Let sup\_p(w, x) be the number of processes counted for x at p, and S\_p(w) := \{x : sup\_p(w, x) \ensuremath{\ge} \ensuremath{\sigma}\_k\} for a window w of guess k.
\end{itemize}

\textbf{Phases \ensuremath{\ell} = 1, 2, \ldots{} (7 rounds each; phase \ensuremath{\ell} occupies rounds 3+7(\ensuremath{\ell}\ensuremath{-}1)+1 \ldots{} 3+7\ensuremath{\ell}).} Every process keeps a current value, initially its input. In phase \ensuremath{\ell}:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Run GC3 on the current value, obtaining (v, \ensuremath{\gamma}). Set the current value to v.
\item
  \emph{King round (1 round).} Every process q sends the signed, phase-tagged message \ensuremath{\langle}king, \ensuremath{\ell}, v\_q\ensuremath{\rangle}\_q to all, where v\_q is its current value.
\item
  \emph{Receive rule.} If \ensuremath{\gamma} = 0 and \ensuremath{\kappa}\_p(\ensuremath{\ell}) = x \ensuremath{\ne} \ensuremath{\perp}, and p received in this round exactly one value u \ensuremath{\in} \{0,1\} carried by valid signatures of x on \ensuremath{\langle}king, \ensuremath{\ell}, u\ensuremath{\rangle}, then p sets its current value to u. Otherwise p keeps its value; this covers
  no message, a malformed message, an invalid signature, a wrong tag, or signatures of x on both values. If \ensuremath{\gamma} \ensuremath{\ge} 1, p keeps its value. An honest king signs exactly one king message per phase and sends it to everyone, so if every honest p has
  \ensuremath{\kappa}\_p(\ensuremath{\ell}) = x \ensuremath{\in} H, every honest p with \ensuremath{\gamma} = 0 adopts v\_x.
\item
  If \ensuremath{\gamma} = 2 and p has not decided, p decides v. It then runs through the end of phase \ensuremath{\ell}+1 and halts.
\end{enumerate}

\textbf{King assignment \ensuremath{\kappa}\_p(\ensuremath{\ell}).} In an odd phase \ensuremath{\ell} = 2r\ensuremath{-}1 (round-robin), \ensuremath{\kappa}\_p(\ensuremath{\ell}) is process (r\ensuremath{-}1) mod n, the same for all p.~In an even phase \ensuremath{\ell} = 2s (prediction slot s), order the windows by guess (increasing k) and then by j. Each window
contributes two consecutive slots: in the first \ensuremath{\kappa}\_p := min S\_p(w), in the second \ensuremath{\kappa}\_p := max S\_p(w), and \ensuremath{\kappa}\_p := \ensuremath{\perp} if S\_p(w) = \ensuremath{\emptyset}. After the last slot, \ensuremath{\kappa}\_p := \ensuremath{\perp}.

\subsection{4.2 Safety shell}\label{safety-shell}

\textbf{Lemma 2 (GC).} If all honest processes run an instance of GC, then (i) if every honest input equals v, every honest process outputs (v, 1), and (ii) if some honest process outputs (u, 1), every honest process outputs value u.

\emph{Proof.} (i) Every honest p receives R1 signatures on v from all n \ensuremath{-} f \ensuremath{\ge} \ensuremath{\tau} honest processes, so p sends an echo message for v, and every honest process receives echo messages for v from at least \ensuremath{\tau} distinct signers in R2. A valid echo
message for w \ensuremath{\ne} v would need \ensuremath{\tau} signatures on \ensuremath{\langle}I,1,w\ensuremath{\rangle}; honest processes sign only v and \textbar F\textbar{} \ensuremath{\le} t \textless{} \ensuremath{\tau}, so none exists. Hence W\_D(p) = W\_E(p) = \{v\} and p outputs (v, 1).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Let honest p output (u, 1). D\_p contains echo messages for u from at least \ensuremath{\tau} \textgreater{} f distinct signers, so one is an honest h. Honest h sent its echo message for u to everyone in R2, so u \ensuremath{\in} W\_D(p') for every honest p'. Suppose
  some honest p' held a valid echo message for w \ensuremath{\ne} u in D\_\{p'\}. Then p' forwarded in R3 a valid echo message for w (it forwards at least one per (signer, value) pair it holds, and the cap never drops the only such message), so w \ensuremath{\in}
  W\_E(p), contradicting W\_E(p) = \{u\}. Hence W\_D(p') = \{u\} and p' outputs value u. \ensuremath{\blacksquare}
\end{enumerate}

\textbf{Lemma 3 (GC3).} If all honest processes run an instance of GC3, then (G1) if all honest inputs equal v, every honest process outputs (v, 2); (G2) if some honest process outputs (u, 2), every honest process outputs (u, \ensuremath{\gamma}) with \ensuremath{\gamma} \ensuremath{\ge} 1;
(G3) if some honest process outputs (u, \ensuremath{\gamma}) with \ensuremath{\gamma} \ensuremath{\ge} 1, every honest process outputs value u.

\emph{Proof.} (G1) Apply Lemma 2(i) twice. (G3) \ensuremath{\gamma} \ensuremath{\ge} 1 means g\_b = 1 with value u; by Lemma 2(ii) for the second GC, every honest v\_b equals u. (G2) Let p have g\_a = 1 with v\_a = w. By Lemma 2(ii) every honest v\_a equals w, so the
second GC has unanimous input w and by Lemma 2(i) every honest process gets (w, 1) from it. Hence every honest \ensuremath{\gamma} \ensuremath{\ge} 1, and the value is w = u. \ensuremath{\blacksquare}

\textbf{Lemma 4 (shell).} For any king assignment whatsoever: (a) Strong Unanimity holds; (b) Agreement holds; (c) call phase \ensuremath{\ell} \emph{unifying} if some honest h satisfies \ensuremath{\kappa}\_p(\ensuremath{\ell}) = h for every honest p.~If \ensuremath{\ell}\_u is the first unifying phase,
every honest process decides by the end of phase \ensuremath{\ell}\_u + 1.

\emph{Proof.} No honest process halts before the end of phase \ensuremath{\ell}\_0 + 1, where \ensuremath{\ell}\_0 is the first phase in which an honest process decides, so all honest processes run every GC3 instance up to phase \ensuremath{\ell}\_0 + 1.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  If all inputs equal v, G1 gives every honest process grade 2 with value v in phase 1, so all decide v.
\item
  At phase \ensuremath{\ell}\_0 some honest p decides u with grade 2. By G2 every honest process has \ensuremath{\gamma} \ensuremath{\ge} 1 and value u, so no honest process adopts a king value and all hold u. Any honest process deciding in phase \ensuremath{\ell}\_0 has grade 2, hence value u by G3. In
  phase \ensuremath{\ell}\_0 + 1 the GC3 input is unanimous u, so by G1 every honest process outputs (u, 2), keeps u, and every undecided process decides u. No honest process remains undecided after phase \ensuremath{\ell}\_0 + 1, so no other value is ever decided.
\item
  If \ensuremath{\ell}\_0 \ensuremath{\le} \ensuremath{\ell}\_u, everyone decides by \ensuremath{\ell}\_0 + 1 \ensuremath{\le} \ensuremath{\ell}\_u + 1. Otherwise all honest processes are active in phase \ensuremath{\ell}\_u. Let v\_h be h's value after GC3; h sends it to everyone. Honest processes with \ensuremath{\gamma} = 0 adopt v\_h. An honest process with \ensuremath{\gamma} \ensuremath{\ge}
  1 holds some u, and by G3 every honest process, h included, holds value u after GC3, so u = v\_h. All honest processes therefore hold v\_h at the end of phase \ensuremath{\ell}\_u, and by G1 all get grade 2 in phase \ensuremath{\ell}\_u + 1 and decide. \ensuremath{\blacksquare}
\end{enumerate}

\textbf{Corollary (O(f) part).} Among processes 0, \ldots, f at least one is honest. It is the king of round-robin phase 2r\ensuremath{-}1 for some r \ensuremath{\le} f+1, so \ensuremath{\ell}\_u \ensuremath{\le} 2(f+1) \ensuremath{-} 1.

\subsection{4.3 Counting and local classification}\label{counting-and-local-classification}

The following are analysis objects only. \ensuremath{\beta} := 4B/\textbar H\textbar. G := \{p \ensuremath{\in} H : e\_p \textless{} \textbar H\textbar/4\} (good views). Q* := \{x : m\_x \ensuremath{\ge} \textbar H\textbar/4\} (contested processes). A := H ~Q* and Z := F ~Q*.

\textbf{Lemma 1 (counting).} \textbar Q*\textbar{} \ensuremath{\le} \ensuremath{\beta} and \textbar H ~G\textbar{} \ensuremath{\le} \ensuremath{\beta}.

\emph{Proof.} Each x \ensuremath{\in} Q* contributes m\_x \ensuremath{\ge} \textbar H\textbar/4 to B = \ensuremath{\Sigma}\_x m\_x, and each p \ensuremath{\in} H ~G contributes e\_p \ensuremath{\ge} \textbar H\textbar/4 to B = \ensuremath{\Sigma}\_p e\_p.~\ensuremath{\blacksquare}

\textbf{Lemma 5 (local classification).} For every p \ensuremath{\in} G and every x \ensuremath{\notin} Q*, c\_p(x) = truth(x). Hence every p \ensuremath{\in} G has c\_p = 1 on A and c\_p = 0 on Z.

\emph{Proof.} Split e\_p = e\_p\^{}H + e\_p\^{}F with e\_p\^{}H = \#\{y \ensuremath{\in} H : a\_p{[}y{]} = 0\} and e\_p\^{}F = \#\{y \ensuremath{\in} F : a\_p{[}y{]} = 1\} = \textbar T\_p \ensuremath{\cap} F\textbar. Then \textbar T\_p \ensuremath{\cap} H\textbar{} = \textbar H\textbar{} \ensuremath{-} e\_p\^{}H.
Byzantine reports in T\_p are arbitrary and there are at most e\_p\^{}F of them. An honest y \ensuremath{\in} T\_p reports a\_y, which is wrong about x for at most m\_x of them.

\begin{itemize}
\tightlist
\item
  If x \ensuremath{\in} H: votes for 1 are at least \textbar H\textbar{} \ensuremath{-} e\_p\^{}H \ensuremath{-} m\_x and votes against at most m\_x + e\_p\^{}F, so (for minus against) \ensuremath{\ge} \textbar H\textbar{} \ensuremath{-} e\_p \ensuremath{-} 2m\_x \textgreater{} \textbar H\textbar{} \ensuremath{-} \textbar H\textbar/4
  \ensuremath{-} \textbar H\textbar/2 \textgreater{} 0.
\item
  If x \ensuremath{\in} F: votes for 1 are at most m\_x + e\_p\^{}F and votes against at least \textbar H\textbar{} \ensuremath{-} e\_p\^{}H \ensuremath{-} m\_x, so (against minus for) \ensuremath{\ge} \textbar H\textbar{} \ensuremath{-} e\_p \ensuremath{-} 2m\_x \textgreater{} 0. \ensuremath{\blacksquare}
\end{itemize}

\subsection{4.4 Windows}\label{windows}

Call window (k, j) \textbf{good} if the cyclic interval {[}s\_\{k,j\}, a) contains no element of Q\emph{, where a is the first element of A at or after s\_\{k,j\}. The set A is non-empty wherever we use it, because \textbar A\textbar{} \ensuremath{\ge}
\textbar H\textbar{} \ensuremath{-} \textbar Q}\textbar{} \textgreater{} 0.

\textbf{Lemma 6 (window counting).} Let n \ensuremath{\ge} 1, 1 \ensuremath{\le} m \ensuremath{\le} n, g := \ensuremath{\lfloor}n/m\ensuremath{\rfloor} and s\_j := \ensuremath{\lfloor}jn/m\ensuremath{\rfloor}. Let Z\_n be partitioned into A \ensuremath{\ne} \ensuremath{\emptyset}, Z and Q. Then the number of bad windows (those with a Q-element in {[}s\_j, a)) is at most (n \ensuremath{-}
\textbar A\textbar)/g + \textbar Q\textbar.

\emph{Proof.} If {[}s\_j, a) contains a Q-element, this interval lies inside a single maximal cyclic run R of non-A positions, and R contains a Q-element. So every bad start lies in a run containing a Q-element. There are at most
\textbar Q\textbar{} such runs, with total length at most n \ensuremath{-} \textbar A\textbar. Consecutive starts are at least g apart, also across the wrap-around, because n \ensuremath{-} \ensuremath{\lfloor}(m\ensuremath{-}1)n/m\ensuremath{\rfloor} \ensuremath{\ge} n/m. So a run of length L \textless{} n contains at most \ensuremath{\lceil}L/g\ensuremath{\rceil}
\ensuremath{\le} L/g + 1 starts. Summing over the runs gives the bound. \ensuremath{\blacksquare}

\textbf{Lemma 7 (a good window exists).} Suppose 1 \ensuremath{\le} k, 32(k+1) \ensuremath{\le} n and \ensuremath{\beta} \ensuremath{\le} k. Then block k contains a good window, and every p \ensuremath{\in} G proposes the same honest process h \ensuremath{\in} A in that window.

\emph{Proof.} By Lemma 1, \textbar Q\emph{\textbar{} \ensuremath{\le} k, and n \ensuremath{-} \textbar A\textbar{} = \textbar F\textbar{} + \textbar H \ensuremath{\cap} Q}\textbar{} \ensuremath{\le} t + k. Let m = 8(k+1) \ensuremath{\le} n/4. Then n/m \ensuremath{\ge} 4, so g = \ensuremath{\lfloor}n/m\ensuremath{\rfloor} \textgreater{} n/m \ensuremath{-} 1 \ensuremath{\ge} (3/4)(n/m). Since t
+ k \textless{} n/2 + n/32 = 17n/32 and k \textless{} m/8, Lemma 6 bounds the number of bad windows by (t+k)/g + k \textless{} (4/3)(17/32)\ensuremath{\cdot}m + m/8 = (17/24 + 3/24)\ensuremath{\cdot}m \textless{} m. So some window (k, j) is good. Let h be the first element
of A at or after s\_\{k,j\}. Every id in {[}s\_\{k,j\}, h) lies in Z, because it contains no A-element (h is first) and no Q*-element (the window is good). By Lemma 5, every p \ensuremath{\in} G has c\_p = 0 on {[}s\_\{k,j\}, h) and c\_p(h) = 1, hence
\ensuremath{\pi}\_p(k, j) = h. \ensuremath{\blacksquare}

\subsection{4.5 Candidate sets}\label{candidate-sets}

\textbf{Lemma 8 (two candidates suffice).} Fix a window w of guess k with 32(k+1) \ensuremath{\le} n, and let U\_w := \ensuremath{\cup}\_\{p\ensuremath{\in}H\} S\_p(w).

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \textbar U\_w\textbar{} \ensuremath{\le} 2.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    If every p \ensuremath{\in} G proposes the same honest h in w and \textbar G\textbar{} \ensuremath{\ge} \ensuremath{\sigma}\_k, then one of the two slots of w is unifying, with king h.
  \end{enumerate}
\end{itemize}

\emph{Proof.} (a) Let Sup\_w(x) := \{y : y is counted for x at some honest p\}. The sets Sup\_w(x) are pairwise disjoint. Suppose y is counted for x at honest p and for x' \ensuremath{\ne} x at honest p'. Then p received y's signature on \ensuremath{\langle}prop, w, x\ensuremath{\rangle} in
round 2, and since y is counted at p, p received no other signature of y for w in round 2, so the relay cap does not drop it and p forwarded it in round 3. Hence p' holds conflicting signatures of y by the end of round 3, and y is not
counted at p', a contradiction. Therefore \ensuremath{\Sigma}\_x \textbar Sup\_w(x)\textbar{} \ensuremath{\le} n.~Each x \ensuremath{\in} U\_w has \textbar Sup\_w(x)\textbar{} \ensuremath{\ge} \ensuremath{\sigma}\_k, and 3\ensuremath{\sigma}\_k = 3(n \ensuremath{-} t \ensuremath{-} k) \ensuremath{\ge} 3((n+1)/2 \ensuremath{-} n/32 + 1) \textgreater{} n.~So \textbar U\_w\textbar{} \ensuremath{\le} 2.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Every y \ensuremath{\in} G is honest. It sends its signed proposal h to everyone in round 2 and never signs another proposal for w, so y is counted for h at every honest p.~Hence sup\_p(w, h) \ensuremath{\ge} \textbar G\textbar{} \ensuremath{\ge} \ensuremath{\sigma}\_k and h \ensuremath{\in} S\_p(w) \ensuremath{\subseteq} U\_w for
  every honest p.~By (a), either U\_w = \{h\} or U\_w = \{h, x\} for a single x. If U\_w = \{h\}, every S\_p(w) = \{h\} and both slots have king h. If U\_w = \{h, x\}, every S\_p(w) is \{h\} or \{h, x\}; if h \textless{} x the first slot
  (min) has king h for everyone, otherwise the second slot (max) does. \ensuremath{\blacksquare}
\end{enumerate}

\textbf{Corollary (O(B/n) part).} Suppose n \ensuremath{\ge} 64 and \ensuremath{\beta} \ensuremath{\le} k\_max(n). Let K be the least power of two with K \ensuremath{\ge} max(\ensuremath{\beta}, 1). Then K \ensuremath{\le} k\_max and \textbar H ~G\textbar{} \ensuremath{\le} \ensuremath{\beta} \ensuremath{\le} K (Lemma 1), so \textbar G\textbar{} \ensuremath{\ge} (n \ensuremath{-} f) \ensuremath{-} K \ensuremath{\ge} \ensuremath{\sigma}\_K. By Lemmas 7
and 8 some slot of block K is unifying (Lemma 7 is applied with k = K, which is valid because \ensuremath{\beta} \ensuremath{\le} K). Its slot index is at most end(K) := \ensuremath{\Sigma}\_\{k=1,2,4,\ldots,K\} 16(k+1) = 32K + 16\ensuremath{\cdot}log\ensuremath{_{2}}K \ensuremath{\le} 48K \ensuremath{\le} 96\ensuremath{\cdot}max(\ensuremath{\beta}, 1). So \ensuremath{\ell}\_u \ensuremath{\le} 2\ensuremath{\cdot}end(K).

\textbf{Stress test (inverted process, f = t).} Take n \ensuremath{\ge} 64, f = t, n = 2t+1, and one honest q0 whose prediction is fully inverted (B = n \ensuremath{-} 1). The Byzantine processes act toward q0 as an honest camp that calls H ~\{q0\} faulty. Then m\_x =
1 for every x, and since t \ensuremath{\ge} 4 (so \textbar H\textbar{} \textgreater{} 4) we have m\_x \textless{} \textbar H\textbar/4, so Q* = \ensuremath{\emptyset}. Moreover G = H ~\{q0\} with \textbar G\textbar{} = t = \ensuremath{\sigma}\_1. Because Q* = \ensuremath{\emptyset}, Lemma 5 gives c\_p = truth on
all of {[}n{]} for every p \ensuremath{\in} G, so for every window (1, j) all p \ensuremath{\in} G propose the first honest id at or after s\_\{1,j\}, the same h for all of G. By Lemma 8(b), slot 1 or slot 2 of block 1 is unifying, that is phase 2 or phase 4, and every
honest process decides by phase 5 whatever the adversary does. The process q0 cannot tell the camps apart, but it does not need to: it uses min S and then max S while G uses h in both. This is a constant number of rounds. For n \textless{}
64 the fallback bound f + 1 \ensuremath{\le} 32 is already constant (Lemma 9). The prediction-dependent quorum object does not exist: GC never uses predictions, and the candidate threshold \ensuremath{\sigma}\_k \textgreater{} n/3 is not a majority.

\subsection{4.6 Round bound}\label{round-bound}

\textbf{Lemma 9.} Let \ensuremath{\mu} := min\{f, B/n\}. Then \ensuremath{\ell}\_u \ensuremath{\le} 192\ensuremath{\cdot}(min\{f, \ensuremath{\beta}\}+1), and every honest process decides by round 10752\ensuremath{\cdot}(\ensuremath{\mu}+1).

\emph{Proof.} Let M := min\{f+1, P\emph{\}, where P} is the index of the first unifying prediction slot (P* = \ensuremath{\infty} if none). By the two corollaries, \ensuremath{\ell}\_u \ensuremath{\le} 2M.

\begin{itemize}
\tightlist
\item
  \emph{Case n \ensuremath{\ge} 64 and \ensuremath{\beta} \ensuremath{\le} k\_max.} P* \ensuremath{\le} 96\ensuremath{\cdot}max(\ensuremath{\beta}, 1) \ensuremath{\le} 96(\ensuremath{\beta}+1), so M \ensuremath{\le} min\{f+1, 96(\ensuremath{\beta}+1)\} \ensuremath{\le} 96(min\{f, \ensuremath{\beta}\}+1).
\item
  \emph{Case n \textless{} 64.} f + 1 \ensuremath{\le} t + 1 \ensuremath{\le} 32.
\item
  \emph{Case n \ensuremath{\ge} 64 and \ensuremath{\beta} \textgreater{} k\_max \ensuremath{\ge} 1.} By maximality of k\_max, 32(2k\_max + 1) \textgreater{} n, so n \textless{} 64k\_max + 32 \textless{} 64\ensuremath{\beta} + 32 and f + 1 \ensuremath{\le} (n+1)/2 \textless{} 32\ensuremath{\beta} + 16.5.
\end{itemize}

In the last two cases M \ensuremath{\le} f + 1 \ensuremath{\le} min\{f+1, 32(\ensuremath{\beta}+1)\} \ensuremath{\le} 32(min\{f, \ensuremath{\beta}\}+1). So in all cases \ensuremath{\ell}\_u \ensuremath{\le} 192(min\{f, \ensuremath{\beta}\}+1). By Lemma 4(c) every honest process decides by the end of phase \ensuremath{\ell}\_u + 1, which is round 3 + 7(\ensuremath{\ell}\_u + 1) \ensuremath{\le} 10 +
1344(min\{f, \ensuremath{\beta}\}+1).

Finally \ensuremath{\beta} = 4B/\textbar H\textbar{} \ensuremath{\le} 8B/(n+1) \ensuremath{\le} 8B/n, so min\{f, \ensuremath{\beta}\} \ensuremath{\le} min\{f, 8B/n\} \ensuremath{\le} 8\ensuremath{\mu}, and the round bound becomes 10 + 1344(8\ensuremath{\mu} + 1) = 10752\ensuremath{\mu} + 1354 \ensuremath{\le} 10752(\ensuremath{\mu}+1). \ensuremath{\blacksquare}

\subsection{4.7 Proof of Theorem 1}\label{proof-of-theorem-1}

Agreement and Strong Unanimity follow from Lemma 4(a,b); these hold for any kings, hence for any predictions. Termination and the round bound follow from Lemma 4(c), the two corollaries and Lemma 9. A process halts at the end of the phase
after it decides, at most 7 rounds later.

\emph{Bits.} The O(f) corollary gives \ensuremath{\ell}\_u \ensuremath{\le} 2t+1, so at most \ensuremath{\ell}\_u + 2 \ensuremath{\le} 2t + 3 \ensuremath{\le} n + 2 phases are executed.

\begin{itemize}
\tightlist
\item
  A GC instance costs O(n\ensuremath{^{2}}\ensuremath{\kappa}) bits in R1. In R2 each process sends at most two echo messages with \ensuremath{\tau} signatures each to n processes, O(n\ensuremath{^{3}}\ensuremath{\kappa}) in total. In R3, by the relay cap, each honest process forwards at most 2n such messages (one per
  signer and value) to n processes; each carries \ensuremath{\tau}+1 signatures, so R3 costs O(n\ensuremath{^{4}}\ensuremath{\kappa}) bits in total, whatever the Byzantine processes send.
\item
  A phase therefore costs O(n\ensuremath{^{4}}\ensuremath{\kappa}) bits and all phases together cost O(n\ensuremath{^{5}}\ensuremath{\kappa}).
\item
  Setup: round 1 costs n\ensuremath{^{3}} bits. Round 2 costs n\ensuremath{^{2}} messages with at most \ensuremath{\Sigma}\_k m\_k \ensuremath{\le} n entries of O(\ensuremath{\kappa}) bits, O(n\ensuremath{^{3}}\ensuremath{\kappa}). Round 3, by the relay cap, costs at most 2 signatures per (window, signer, receiver) and process: O(n) windows \ensuremath{\times} n signers \ensuremath{\times}
  2 \ensuremath{\times} n receivers \ensuremath{\times} O(\ensuremath{\kappa}) per process, O(n\ensuremath{^{4}}\ensuremath{\kappa}) in total.
\end{itemize}

The total is O(n\ensuremath{^{5}}\ensuremath{\kappa}). \ensuremath{\blacksquare}

\subsection{\texorpdfstring{4.8 Finite census and domain coverage (\texttt{C1})}{4.8 Finite census and domain coverage (C1)}}\label{finite-census-and-domain-coverage-c1}

\texttt{verification/census.py} is deterministic, uses only the Python standard library and exact integers, and exits 0 iff all checks hold (about 18 s). It checks the following; the first three columns are the checked domain and the last
says what is \emph{not} covered.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Group
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Lemma
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Checked domain
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What the domain does not cover
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
GC & Lemma 2 & all adversary choices in an abstract message model (R1 vote counts per receiver, valid echo sends per receiver, R3 forwards), n \ensuremath{\in} \{3, 4\}, all f \ensuremath{\le} t, binary inputs & general n (proof in \S{}4.2); the abstract model is not the
full signature protocol \\
GC3 & Lemma 3 & all output profiles allowed by the GC interface, 3 honest processes, binary & general n (proof in \S{}4.2) \\
WIN & Lemma 6 & all labelings of Z\_n into \{A, Z, Q\}, n \ensuremath{\le} 9, all m \ensuremath{\le} n & n \textgreater{} 9 (proof in \S{}4.4) \\
ADM & Lemma 7, 8(a) arithmetic & inequalities (t+k)/g + k \textless{} m and 3\ensuremath{\sigma}\_k \textgreater{} n for n \ensuremath{\in} {[}64, 5000{]}, 1 \ensuremath{\le} k \ensuremath{\le} n/32 \ensuremath{-} 1 & n \textgreater{} 5000 (symbolic proof in \S{}4.4, \S{}4.5); the combinatorial conclusion of Lemma 7 is
not enumerated \\
FALL & Lemma 9 & t + 1 \ensuremath{\le} 32(k\_max + 1) and end(K) \ensuremath{\le} 48K, n \ensuremath{\in} {[}3, 5000{]} & n \textgreater{} 5000 (symbolic proof in \S{}4.6) \\
END & Theorem 1, item 2 & the exact schedule bound against 10752(\ensuremath{\mu}+1): all n \ensuremath{\le} 80, all f \ensuremath{\le} t, all B \ensuremath{\le} n\ensuremath{^{2}} (exhaustive); n \ensuremath{\in} {[}81, 3000{]}, all f \ensuremath{\le} t, at every breakpoint of the piecewise-constant bound & n \textgreater{} 3000 (symbolic
proof in \S{}4.6); the schedule bound is the arithmetic form of Lemmas 4(c) and 9, not a protocol execution \\
SIM & Lemmas 5, 7, 8 & king-selection layer at f = t, n \ensuremath{\in} \{65, 129\}: 3 profiles \ensuremath{\times} 6 Byzantine proposal strategies at n = 65 and 5 profiles \ensuremath{\times} 6 at n = 129 (48 runs). The profiles are two camps with an inverted process, a contested process
in front plus an inverted process, spread small errors, and two profiles inside the guaranteed regime \ensuremath{\beta} \ensuremath{\le} k\_max. The strategies are silent, mimic q0, Byzantine candidate, second honest candidate, split and equivocate. In every run &
U\_w \\
\end{longtable}
}

\textbf{Domain-coverage argument.} The census is evidence for finite, arithmetic parts of the proof and nothing more. Each census group covers a statement about finitely many small parameters or a closed-form inequality, and in every case
where the census domain is bounded, the written proof of the same statement for all parameters is in \S{}4.2--\S{}4.6. In detail: Lemma 2 is exhaustively enumerated only for n \ensuremath{\in} \{3, 4\}, and Lemma 6 only for n \ensuremath{\le} 9; the arithmetic inequalities of
Lemmas 7, 8 and 9 are checked up to n = 5000 (and the full round bound up to n = 3000 at all breakpoints), while \S{}4.4--\S{}4.6 prove them symbolically for all n.~The conclusion of Lemma 7 (that every p \ensuremath{\in} G proposes the same honest process),
the common-king property of Lemma 8(b) beyond the sampled adversaries, and the full protocol with signatures, relaying and arbitrary Byzantine behavior are covered only by the written proof. The checker therefore cannot refute Theorem 1
except through an arithmetic slip, and its success does not establish it.

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{itemize}
\tightlist
\item
  \textbf{Static adversary, binary inputs.} Only a static adversary and binary inputs are claimed. Adaptivity: every argument uses only that processes never corrupted send identical signed messages to all and never sign conflicting
  statements, that at most t processes are corrupted overall, and unforgeability, with B defined over the never-corrupted set. We therefore expect the theorem against an adaptive adversary without after-the-fact message removal, but we
  claim and audit only the static case. Multi-valued inputs: Lemmas 2--4 use binary values only in the bit count, so multi-valued Strong Unanimity should follow with polynomial bits when the value domain is polynomial. We have not written
  that out.
\item
  \textbf{Communication.} The O(n\ensuremath{^{5}}\ensuremath{\kappa}) bit complexity is far above the O(n\ensuremath{^{2}}\ensuremath{\kappa}) achieved at fixed slack t \textless{} (1/2 \ensuremath{-} \ensuremath{\varepsilon})n.~Communication efficiency at optimal resilience is open. The constant 10752 and the bit bound are not optimized.
\item
  \textbf{Proof status.} The proof is by hand and not machine-checked. The census checks only finite and arithmetic lemmas (\S{}4.8). The proposal-layer simulation omits selective round-3 disclosures.
\item
  \textbf{Errata found in internal checking.} An internal automated check found a strictness slip (8B/(n+1) \textless{} 8B/n fails at B = 0; the proof uses \ensuremath{\le}, which suffices). It also found that the stress-test assertions need the two-slot
  argument of Lemma 8 and the existence of block 1, which requires n \ensuremath{\ge} 64. Both are fixed in this version.
\item
  \textbf{Novelty.} The shell components are classical. The author did no literature search, and the screen of later citing work was partial, so priority and novelty are not verified.
\item
  \textbf{Failed mechanisms (not part of the theorem).} Two earlier designs are refuted. (M1) Prediction-filtered Dolev--Strong interactive consistency fails at O(1) rounds, because a single honest process that trusts one Byzantine signer
  is handed a chain of Byzantine signatures at the last round that nobody else sees (this is the Dolev--Strong last-round problem), and a fully inverted process rejects all honest chains. (M2) Locally weighted classification with a
  rank-based common king fails: one contested process with the smallest id, classified honest by half of the good-view processes and faulty by the other half, shifts every later rank by one between the two halves. The repair is Theorem 1:
  evenly spaced id-windows, a support-filtered candidate set tried in both id orders, and all safety moved into the prediction-independent shell. A majority-support variant fails at f = t, which is why both candidates are tried.
\item
  \textbf{Open.} Is O(n\ensuremath{^{2}}\ensuremath{\kappa}) bits (or O(n\ensuremath{^{3}}\ensuremath{\kappa})) achievable at t = \ensuremath{\lfloor}(n\ensuremath{-}1)/2\ensuremath{\rfloor} with the same round bound? Does a matching lower bound hold in the constant?
\end{itemize}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\subsection{6.1 Provenance and review}\label{provenance-and-review}

The protocol, the proofs and the checker were produced by an automated research workflow and are published by scidis Discoveries. Two blind re-derivations of the proof by automated referees from different model families found no blocking
defects; they raised the two errata of \S{}5, which are fixed. These are internal automated checks. \textbf{No human, peer or external review has taken place.} The related literature was not searched by the authors, and the citing-work screen
was partial.

\subsection{6.2 Verification summary}\label{verification-summary}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Claim ID
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Method
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Command / Reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Outcome
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{T1} & Analytical proof (hand-written) & \S{}4 of this paper & Manual review; not machine-checked \\
\texttt{C1} & Exact computation & \texttt{python3\ verification/census.py} (via \texttt{python3\ tools/verify.py\ authenticated-ba-predictions-optimal-resilience}) & Exit 0; prints the line \texttt{CHECKS\ \{\ldots{}\}} with all ten checks true
and a summary line with \texttt{"cases\_\allowbreak{}checked":\ 26999098} and \texttt{"endpoint\_\allowbreak{}holds":\ true} \\
\end{longtable}
}

\subsection{6.3 References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Ben-David et al., \emph{Byzantine Agreement with Predictions}, PODC 2025, arXiv:2505.01793.
\item
  Dufay, Dzulfikar, Gilbert, \emph{Predictions Can Only Help! Communication Efficient Byzantine Agreement with Predictions}, arXiv:2605.12935.
\item
  \emph{Resilient Byzantine Agreement with Predictions}, arXiv:2605.19452.
\item
  \emph{Decoupling Faults from Uncertainty: Message-Efficient Byzantine Agreement with Local Predictions}, arXiv:2611.31202.
\item
  Prior work on the unauthenticated t \textless{} n/3 setting, arXiv:2611.11370 (cited by identifier only).
\end{enumerate}

\end{document}